\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Two settings per slot suffice for a one-call quantum switch witness}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{23 December 2026. Revision 2; disclosure and references updated 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How small can the local unitary menus be if the full terminal output of
a qubit quantum switch is accessible? Two nonorthogonal settings at
each slot are sufficient and minimal: two explicit identity--rotation
menus yield four output states no convex mixture of deterministic
one-call definite-order circuits can reproduce. The competitor may use
arbitrary quantum memory, but receives no classical setting labels.
The proof uses preservation of four overlaps under purification, not
tomographic spanning of the local channels. It also yields a
four-setting normalized binary test with a rigorous nonzero error
gap. The same menus also separate the switch with any nonzero control
coherence, using three target calibrations and a joint observable;
complete control dephasing has an exact ordered simulation.
These statements concern the specified black-box query model and
a trusted joint terminal measurement, not device-independent causality.
\end{abstract}

\section{Physical comparison}
Put \(X,Y,Z\) for the usual Pauli matrices and prepare
\(\psi=|+y\rangle\) on the target, with \(Y\psi=\psi\), and \(|+\rangle\)
on the control. Independently at each slot choose between the identity
and one recorded unitary channel:
\[
 U_0=V_0=I,\qquad U_1=U=cI+i sX,\qquad V_1=V=cI+i sZ,\qquad
 c=\tfrac12,\quad s=\tfrac{\sqrt3}{2}.
\]
Here angles are wavefunction rotation parameters, not Bloch rotation
angles. Global phases on the local unitary representatives do not
affect the switch's output density operator. The pure joint output is
\[
 f_{ab}=\frac{|0\rangle V_b U_a\psi+|1\rangle U_aV_b\psi}{\sqrt2},
 \qquad a,b\in\{0,1\}.
\]
In the comparator, the two unknown slot channels are called exactly
once each, in a fixed order, with arbitrary preparation, sequential
memory, deterministic CPTP interleavings and fixed postprocessing.
The null also permits input-independent mixtures of the two orders.
It is not granted a classical copy of either setting. The final
analyzer can receive the setting labels only after the control and
target have been emitted, so the analyzer can select its own trusted
measurement without feeding settings into the comparator.
No success conditioning, extra use of a channel, or access to a
slot environment is permitted.

Causal witnesses already separate the unrestricted quantum switch
from causally separable processes \cite{araujo,branciard}, and
black-box simulation on broad channel families has independent
query-complexity bounds \cite{query}. Those comparisons do not give
the cardinality result proved here for a fixed target input,
two nonorthogonal menus and a joint terminal analyzer.
In particular, a different binary menu of distinguishable Pauli
channels is not adequate: a simulator can first identify a channel
from its orthogonal Choi states and then implement the known
controlled action. Nonorthogonality in the present construction is
essential to the saturation argument.

The Sagnac experiment of Str\o mberg et al.\ \cite{sagnac} used a promise discrimination task with 52 commuting or anticommuting pairs rather than four joint-state settings. The full-process threshold in our earlier work \cite{tao128} concerns a different six-qubit partially dephased process with an open coherent past port and global white noise. Neither result supplies the present minimal hidden-label unitary-menu criterion.

\begin{samepage}
\begin{theorem}
The four joint density operators \(|f_{ab}\rangle\langle f_{ab}|\)
cannot be reproduced by the stated null. In fact, with uniformly
selected settings and the normalized binary projectors
\(\{|f_{ab}\rangle\langle f_{ab}|,I-|f_{ab}\rangle\langle f_{ab}|\}\),
the ideal switch acceptance is one, while any stated null has average
acceptance at most \(1-1/200000\). If one menu is a singleton, a
fixed-order one-call simulation exists for the unitary switch in
this model. Thus two settings are necessary on both sides and
sufficient for this specific experiment.
\end{theorem}
\end{samepage}

\section{Exact overlap obstruction}
Let \(G_{ab,a'b'}\) be the inner products of the simulator's
global purified states after the second query and fixed output
isometry. All memory, deferred measurement records, and discarded
registers can be retained in its environment. For order \(A\) then \(B\),
let \(a_0,a_1\) be the normalized states just before \(B\), including the
actual input wire of \(B\). The first call acts on a fixed purified
input; since \(U+U^\dagger=2cI\), the inner product
\(g=\langle a_0,a_1\rangle\) has real part \(c\).
The identities for the second query give
\begin{align}
 G_{00,10}&=g,\qquad
 \operatorname{Re}G_{00,01}=c, \\
 G_{00,11}+G_{01,10}
   &=\langle a_0|(V+V^\dagger)|a_1\rangle=2cg . \label{sum}
\end{align}
All tensor identity factors on private memory are implicit.
The exact switch output overlaps \(M_{ab,a'b'}=\langle
f_{ab},f_{a'b'}\rangle\) needed here are
\[
 M_{00,10}=M_{00,01}=c,\qquad
 M_{00,11}=c^2,\qquad M_{01,10}=c^2+i s^2.
\]
Indeed \(X,Z\) have zero expectation in \(\psi\), \(ZX=iY\),
and the anticommutator of \(X,Z\) vanishes. In an exact simulator
whose reduced outputs are pure, write its purified states as
\(f_{ab}\otimes e_{ab}\) with unit \(e_{ab}\), absorbing
global phases in the environment states.
The first two real-part equalities force
\(e_{00}=e_{10}=e_{01}\), since the real part of a unit-vector
overlap is at most one and \(c>0\). Hence \(g=c\) and
\(G_{01,10}=c^2+i s^2\). Equation~\eqref{sum} forces
\(G_{00,11}=c^2-i s^2\). But a purification of the specified
outputs has \(|G_{00,11}|\le |M_{00,11}|=c^2\),
whereas \(|c^2-i s^2|=\sqrt{10}/4>c^2\).
In order \(B\) then \(A\) the same reasoning swaps the slot
labels and uses the complex conjugate overlap; the contradiction
is identical.

The argument is independent of any memory dimension or
distinguishability measurement performed inside the simulator. A
mixture exactly producing each of the four pure states would have to
produce those states in every component of positive mixture weight,
by positivity and rank one. Thus mixing the orders does not help.
The result is an obstruction for four joint output states, not a
claim about the control marginal alone.

\section{A conservative explicit noise margin}
Let the error at setting \(ab\) be
\(e^{\rm prob}_{ab}=1-\langle f_{ab}|\rho_{ab}|f_{ab}\rangle\).
If all four errors in a fixed order are at most
\(\epsilon=1/50000\), each normalized purified output can be
approximated by a product \(f_{ab}\otimes e_{ab}\) at vector
distance at most \(d=\sqrt{2\epsilon}\). This follows by normalizing
its projection onto the subspace \(f_{ab}\otimes\mathcal H_{\rm env}\);
the squared distance is \(2-2\sqrt{1-e^{\rm prob}_{ab}}\).
Each purified overlap therefore differs from
\(M_{ab,a'b'}\langle e_{ab},e_{a'b'}\rangle\) by at most \(2d\).

The first two real-part constraints imply
\(\|e_{00}-e_{10}\|,\|e_{00}-e_{01}\|\le2\sqrt{d/c}\).
In particular \(|g-c|\le2\sqrt{cd}+2d\), and, writing
\(m=|c^2+i s^2|=\sqrt{10}/4\),
\[
 |G_{01,10}-(c^2+i s^2)|\le4m\sqrt{d/c}+2d,\qquad
 |G_{00,11}|\le c^2+2d .
\]
Combining these estimates with~\eqref{sum} would give
\[
  m-c^2\le (4c\sqrt c+4m/\sqrt c)\sqrt d+(4c+4)d
      \le 6(\sqrt d+d).
\]
But \(d<13/2000\), \(\sqrt d<81/1000\), so the right side is below
\(0.525\), while \(m-c^2>0.54\). Hence each fixed-order strategy
has some setting error larger than \(\epsilon\), and its average
error is at least \(\epsilon/4=1/200000\).
The average is affine in the output table, so the same bound holds
for all input-independent mixtures. This proof does not require
the approximate simulator's reduced outputs to be pure.

If only the switch control is dephased, multiplying its
off-diagonal control blocks by \(\gamma\in[0,1]\), the ideal-state
projector in every setting succeeds with probability \((1+\gamma)/2\)
because both control branches have weight \(1/2\).
The displayed witness therefore separates from the same null for
\(\gamma>1-10^{-5}\). This is a sufficient bound, not the exact
dephasing threshold or a hardware-precision claim.

\section{Exact threshold when only the control dephases}
Branciard proved persistence at every nonzero control coherence for
the full process \cite{branciard}. We ask whether this still holds
for the same four fixed settings and the same fixed target input.
It does, but the ideal-state projector of the preceding section is
not the readout at small coherence. We use three target-only
calibration probabilities and one trusted joint observable.

\begin{theorem}
On the four settings above, the output of the switch with control
blocks dephased by a factor \(\gamma\in[0,1]\) admits a one-call
definite-order simulation exactly when \(\gamma=0\). In particular,
no additional unitary settings are needed below the ideal-projector
threshold. In the calibrated finite experiment the separation can
also be witnessed with nonzero error tolerance for every fixed
\(\gamma>0\).
\end{theorem}

\paragraph{What the first three settings force.}
Write \(t_{00}=\psi,t_{01}=V\psi,t_{10}=U\psi\), and let
\(t_-=VU\psi,\ t_+=UV\psi\). At each calibration setting \(00,01,10\),
the reduced target is the ideal pure state irrespective of dephasing.
In a fixed order \(A\) then \(B\), exact target purity factors
each global output as \(t_i\otimes\chi_i\), now putting the
emitted control \emph{and} private environment together in
\(\chi_i\). The first two real-part overlap equalities used in
\eqref{sum} force one common unit vector \(\chi\). Equation
\eqref{sum} gives \(G_{00,11}=c^2-is^2\). Also
\(G_{01,11}=G_{00,10}=c\), since the same final unitary \(V\)
is applied in both histories of the left-hand side.
Consequently the overlaps of the true global output at setting
\(11\) with \(\psi\otimes\chi\) and \(V\psi\otimes\chi\)
are exactly those of \(t_-\otimes\chi\). These two vectors span
the target qubit tensored with the common \(\chi\). The projection
onto that space has full norm, forcing the entire output to be
\(t_-\otimes\chi\). Swapping the slots forces \(t_+\)
in the reversed order. A mixture matching the three pure target
calibrations must match them in each component almost surely,
by positivity. Thus every exact null compatible with the
calibrations has a separable joint state at setting \(11\).

\paragraph{Control coherence cannot be attributed to such a null.}
The two vectors \(t_-,t_+\) have overlap
\((-1+3i)/8\) and are independent. Let \(T\) have these vectors
as its columns in the computational target basis, and let
\(D=T^{-1}/2\). The least singular value of \(T\) is
\(\sqrt{1-\sqrt{10}/8}>1/2\), so \(D\) is a contraction.
For the singlet \(\xi=(|01\rangle-|10\rangle)/\sqrt2\),
use the Hermitian observable
\[
 W=(I\otimes D)^\dagger (|\xi\rangle\langle\xi|)^{\Gamma_c}
       (I\otimes D),
\]
where \(\Gamma_c\) is transposition on the control alone in its
computational basis. It is nonnegative on all separable
states and has \(\|W\|\le1/2\). The two switch branches at
\(11\) filter to \(|00\rangle/2,|11\rangle/2\); the filtered
dephased state has diagonal weights \(1/8\) and coherence
\(\gamma/8\). Hence \(\langle W\rangle=-\gamma/8\).
At \(\gamma=0\) choose either order with equal probability and
emit its classical flag: this reproduces all four joint states
exactly. The measured observable is not a postselection protocol:
one may directly measure its spectral projections without
discarding trials.

\paragraph{An explicit, conservative error tolerance.}
Let \(e\) be the sum of the three target calibration failure
probabilities. For any fixed-order strategy with \(0<e\le1\)
write \(d=\sqrt{2e}\) and project each of the three global
states onto its prescribed target factor. The original vector
is within \(d\) of a normalized product with environment
\(\chi_i\). If a projection vanishes, an arbitrary unit
environment gives distance at most \(\sqrt{2}\le d\)
in that endpoint case. As in the real-part saturation argument,
\(\|\chi_i-\chi_{00}\|\le\sqrt{8d}\) for \(i=01,10\).
Each of the three global states is therefore at distance at
most \(L=d+\sqrt{8d}<5e^{1/4}\) from its target tensored with
\(\chi=\chi_{00}\). Their pairwise overlaps differ from the
reference ones by at most \(2L\).
By \eqref{sum} the true overlap \(G_{00,11}\) differs from
the ordered reference by at most \(4L\), and
\(G_{01,11}=G_{00,10}\) differs by at most \(2L\).
Inserting the product references on the bra side raises these
bounds to \(5L\) and \(3L\). The coefficients of \(t_-\)
in the basis \(\{\psi,V\psi\}\) have sum of absolute values
at most two: the smallest basis Gram eigenvalue is \(1/2\).
Thus the distance of the setting-\(11\) global state from
\(t_-\otimes\chi\) is at most \(\sqrt{20L}\le10e^{1/8}\).
Trace norm between the reduced states is bounded by twice that
distance, giving \(\langle W\rangle\ge-10e^{1/8}\).
The same bound for the reversed order follows by exchanging the
slots. For \(e>1\) it holds trivially by \(\|W\|\le1/2\);
\(e=0\) is the exact proof. Concavity of \(e^{1/8}\) gives
the same bound for arbitrary allowed mixtures. In particular
calibration failure sum below \((\gamma/160)^8\) rules out
the null if the independently measured expectation is at most
\(-\gamma/16\). This is a sufficient accuracy requirement,
not a sharp small-coherence rate. The result addresses dephasing
of the control only, not generic target noise, device independence
or experimental calibration specifications.

\section{Why a singleton fails}
If the \(A\)-menu is the singleton \(\{U\}\), apply the known
control-conditioned \(U\) before the sole \(B\) query in branch zero,
and apply the known control-conditioned \(U\) after that query
in branch one. This is a deterministic fixed-order simulator of
the switch on every state of the two logical registers, even for
arbitrary unitary choices at \(B\); the required single call to
the known \(A\) box can be made on a dummy input. The corresponding
reversed construction works for a singleton at \(B\). Both
constructions respect the stated comparator, which allows fixed
known gates and private ancillary registers. There is no assertion
of optimal finite-error constants, perfect discrimination
of the two rotations, or device-independent causality.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{Data and code availability}
No external dataset is required. The supplied overlap checker is included in the supplementary archive; the state-vector and inequality proof is self-contained.

\end{document}